\documentclass[10pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage{microtype}
\usepackage[margin=24mm]{geometry}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\title{Zero-sum arithmetic progressions in zero-sum $\{-r,s\}$-sequences}
\author{Wenkai Yang}
\address{Center for Combinatorics\\
Nankai University\\
Tianjin 300071, P.R. China}
\email{9820250116@nankai.edu.cn}

\date{}

\begin{document}
\begin{abstract}
Let $r,s,m$ be positive integers and $k=(r+s)m$.
Let $M(r,s,k)$ be the smallest positive integer $n$ such that every zero-sum $\{-r,s\}$-sequence of length at least $n$ has a zero-sum subsequence indexed by a $k$-term arithmetic progression.
In 2016, Caro, Hansberg and Montejano conjectured that $M(r,s,k)=\Theta_{r,s}(k^2)$.
Sun proved this for $(r,s)\in\{(1,1),(1,2)\}$.
We prove the conjecture and obtain $M(r,s,k)=rsm^2-\min\{r,s\}m+1$ for infinitely many $m$.
Thus Sun's upper bound $M(r,s,k)\le\frac{rs}{(r+s)^2}k^2+O_{r,s}(k)$ has the optimal leading constant.
\end{abstract}
\maketitle

\section{Introduction}

Let $r,s,m$ be positive integers, $h=r+s$ and $k=hm$.
For a function $f\colon[n]\to\{-r,s\}$, where $[n]=\{1,\ldots,n\}$, let $f(A)=\sum_{i\in A}f(i)$ for $A\subseteq[n]$.
Suppose that $f([n])=0$ and $n\ge k$.
If $x$ entries are equal to $-r$, then $rx=s(n-x)$.
Thus the sequence $f(1),\ldots,f(n)$ contains $sn/h\ge sm$ entries equal to $-r$ and $rn/h\ge rm$ entries equal to $s$.
Any $sm$ entries equal to $-r$ and $rm$ entries equal to $s$ form a zero-sum subsequence of length $k$.
How large must $n$ be to ensure the existence of a $k$-term arithmetic progression $A\subseteq[n]$ with $f(A)=0$?

In 1961 Erd\H{o}s, Ginzburg and Ziv \cite{EGZ} proved that every sequence of length $2t-1$ over $C_t$, $t\ge2$, has a zero-sum subsequence of length $t$.
Gao \cite{Gao96} extended this result to finite abelian groups $G$ by showing that the minimum length which guarantees a zero-sum subsequence of length $|G|$ is $|G|+\mathsf D(G)-1$, where $\mathsf D(G)$ is the Davenport constant of $G$.
For further results on zero-sum subsequences of prescribed length, see the survey of Gao and Geroldinger \cite{GG06}.

Geroldinger and Zhong suggested requiring the whole sequence to have sum zero \cite[Definition~1, footnote~3]{AMSSV}.
For an integer $q\ge2$, Augspurger, Minter, Shoukry, Sissokho and Voss \cite[Theorem~2]{AMSSV} established the following criterion.
The condition $\operatorname{lcm}(1,\ldots,2q-1)\mid k$ is necessary and sufficient for every sufficiently long zero-sum sequence over $\{-q,\ldots,q\}$ to have a zero-sum subsequence of length $k$.
Under this condition Berger \cite{Berger} determined the minimum length $k+q(q-1)$ of the whole sequence.
A permutation preserves the lengths of zero-sum subsequences but can destroy all zero-sum progressions of a prescribed length.

In 1964 Roth \cite{Roth} established the lower bound $\max_A|f(A)|\ge c n^{1/4}$ for every $f\colon[n]\to\{-1,1\}$, where $c>0$ is absolute and $A$ runs over all arithmetic progressions in $[n]$.
Matou\v{s}ek and Spencer \cite{MS} showed that the exponent $1/4$ is best possible.
Motivated by this discrepancy problem, Caro, Hansberg and Montejano studied the minimum of $|f(A)|$ for prescribed $|A|$ and bounded $|f([n])|$.
In 2016 they posed two extremal problems for zero-sum $\{-r,s\}$-sequences \cite[Problems 1 and 2]{CHM}.
Let $M(r,s,k)$ be the smallest positive integer $n_0$ such that whenever $n\ge n_0$ and $f\colon[n]\to\{-r,s\}$ satisfies $f([n])=0$, there is a $k$-term arithmetic progression $A\subseteq[n]$ with $f(A)=0$.
Restricting $A$ to intervals defines $N(r,s,k)$, so $M(r,s,k)\le N(r,s,k)$.
Both quantities are symmetric in $r$ and $s$ since changing $f$ to $-f$ preserves all zero sums.

Caro, Hansberg and Montejano \cite[Conjectures 5.4 and 5.6]{CHM} conjectured that
\[
 N(r,s,k)\le \frac{rs}{h^2}k^2+O_{r,s}(k)
 \quad\text{and}\quad M(r,s,k)=\Theta_{r,s}(k^2).
\]
In all asymptotic estimates $k$ tends to infinity through multiples of $h$.
The implied constants and the lower bound on $k$ may depend on $r$ and $s$.

The exact value of $N(1,1,k)$ for even $k\ge6$ was determined in \cite{CHM}.
In 2021 Sun \cite[Theorem 1.11]{Sun} determined $N(r,s,k)$ for coprime $r<s$ and all sufficiently large multiples $k$ of $h$.
These results settle Conjecture~5.4, since division by $\gcd(r,s)$ preserves all zero sums and $rs/h^2$, and $h/\gcd(r,s)$ still divides $k$.
By $M(r,s,k)\le N(r,s,k)$, only the lower bound in Conjecture~5.6 remained open in general.
A construction for this bound must exclude zero-sum $k$-term progressions simultaneously for all common differences $1\le d\le(n-1)/(k-1)$.

Sun \cite[Theorems 1.14 and 1.15, Corollary 4.8]{Sun} proved Conjecture~5.6 for $(r,s)=(1,1)$ and $(1,2)$ and obtained $M(r,s,k)=\Omega_{r,s}(k^{1.475})$ in general.
He asked whether these lower bounds could be improved \cite[Problem~5.1]{Sun}.
Li's estimate for primes in short intervals \cite[Theorem~3]{Li} together with Sun's construction yields $M(r,s,k)=\Omega_{r,s}(k^{1.48+\varepsilon})$ for some absolute $\varepsilon>0$ (see Section~\ref{sec:shifts}).

We prove a quadratic lower bound for all $r,s$, confirming Conjecture~5.6 of Caro, Hansberg and Montejano \cite{CHM}.
For unrestricted indices $n\ge k$ suffices, whereas arithmetic progressions require a length of order $k^2$ even when the common difference may vary.

\begin{theorem}\label{thm:bounds}
For any positive integers $r,s$, as $k$ tends to infinity through multiples of $h=r+s$, we have
\[
 \frac{rs}{h(h+\min\{r,s\})}k^2-O_{r,s}(k)
 \le M(r,s,k)\le N(r,s,k)\le \frac{rs}{h^2}k^2+O_{r,s}(k).
\]
\end{theorem}

The ratio of the leading constants in the lower and upper bounds is $h/(h+\min\{r,s\})\ge2/3$, since $\min\{r,s\}\le h/2$.
In particular, $M(1,2,k)\ge k^2/6-O(k)$, with $1/6$ in place of $2/21$ in Sun's lower bound \cite[Corollary 4.8]{Sun}.

Our construction in Section~\ref{sec:bounds} has period $k+1$.
By Proposition~\ref{prop:period}, the leading constant in the lower bound is best possible for this period.

For odd $m\ge3$, the bound $M(1,1,2m)\le N(1,1,2m)=m^2$ is strict when $m$ is composite \cite[Proposition~5.5]{CHM} and attained when $m$ is prime \cite[proof of Theorem~4.10]{Sun}.
Sun \cite[Problem~5.2]{Sun} observed that $rs/h^2$ is best possible in the upper bound for $M(r,s,k)$ when $\min\{r,s\}=1$ and asked whether it can be reduced for some $r,s>1$.
For each pair $r,s$, we show that $M(r,s,k)=N(r,s,k)$ for infinitely many $k$ and determine their common value.

\begin{theorem}\label{thm:exact}
Let $r,s$ be positive integers with $r\le s$, and let $h=r+s$.
For infinitely many positive integers $m$, we have
\[
 M(r,s,k)=N(r,s,k)=rs m^2-rm+1,\qquad k=hm.
\]
More precisely, suppose that $h\mid m$ and that either $h$ is odd or $4\mid m$.
Then the equality holds whenever $k-c$ is prime for some integer $c$ with $1\le c\le h/r$.
\end{theorem}

Thus $rs/h^2$ is best possible in Sun's upper bound for every pair $r,s$ (Corollary~\ref{cor:limsup}).

Sun \cite[Definition~4.2]{Sun} called a nonnegative integer $\alpha$ a good shift if $k+\alpha$ is coprime to every sum of $\alpha$ entries in $\{-r,s\}$.
He asked which pairs $r,s$ admit a constant $B$ such that every positive multiple $k$ of $h$ has a good shift $\alpha\le B$ \cite[Problem~5.3]{Sun}.
For coprime $r<s$, such a bound would imply $M(r,s,k)=\Omega_{r,s}(k^2)$ by Sun's construction \cite[Theorem~4.6]{Sun}.
Theorem~\ref{thm:shifts} shows that for coprime $r\le s$ such a bound exists if and only if $(r,s)\in\{(1,1),(1,2)\}$.
Our construction of period $k+1$ works even when $\gcd(k+1,rs)>1$ and hence $1$ is not a good shift.

\section{Preliminaries}

For $f\colon[n]\to\{-r,s\}$ and $A\subseteq[n]$, we have
\[
 f(A)=s|A|-h|\{i\in A:f(i)=-r\}|=h|\{i\in A:f(i)=s\}|-r|A|.
\]
In particular, if $|A|=k=hm$, then $h\mid f(A)$, and $f(A)=0$ if and only if exactly $sm$ entries on $A$ are equal to $-r$, or equivalently, exactly $rm$ are equal to $s$.

In Sections~\ref{sec:bounds} and~\ref{sec:exact} we count entries of a prescribed sign at indices in an arithmetic progression.
For a sequence of period $\ell$, we represent the residue classes modulo $\ell$ by the integers in $[\ell]$ and use the following result of Sun \cite[Proposition 3.1]{Sun}.

\begin{lemma}\label{lem:residues}
Let $a,d,\ell$ be positive integers and $g=\gcd(d,\ell)$.
Among the integers $a,a+d,\ldots,a+(\ell-1)d$, exactly $g$ are congruent to $i$ modulo $\ell$ for each $i\in[\ell]$ with $i\equiv a\pmod g$.
No other residue class modulo $\ell$ contains any of these integers.
\end{lemma}

Let $\pi(n)$ denote the number of primes in $[n]$, and let $\log$ denote the natural logarithm.
For Sections~\ref{sec:exact} and~\ref{sec:shifts} we recall the Chinese remainder theorem, Dirichlet's theorem on primes in arithmetic progressions and an upper bound for $\pi(n)$ \cite[Theorems 5.26, 7.9 and 4.6]{Apostol}.

\begin{lemma}\label{lem:nt}
For every positive integer $n$ the following assertions hold.
\begin{enumerate}
\item If $n=m_1\cdots m_j$, where $m_1,\ldots,m_j$ are pairwise coprime positive integers, then for any integers $a_1,\ldots,a_j$ the system $x\equiv a_i\pmod{m_i}$, $1\le i\le j$, has a unique solution modulo $n$.
\item If $a$ is an integer with $\gcd(a,n)=1$, then there are infinitely many primes $p\equiv a\pmod n$.
\item If $n\ge2$, then $\pi(n)<6n/\log n$.
\end{enumerate}
\end{lemma}

\section{Quadratic bounds}\label{sec:bounds}

\begin{proof}[Proof of Theorem~\ref{thm:bounds}]
We first prove that $N(r,s,k)\le\max\{k,rs m^2+|s-r|m\}$.
Let $n\ge k$ and let $f\colon[n]\to\{-r,s\}$ satisfy $f([n])=0$.
Suppose that $f(A)\ne0$ for every interval $A\subseteq[n]$ of length $k$.
Since $k=hm$, the sum over each such interval is a nonzero multiple of $h$.
For $1\le i\le n-k$, the sums over the intervals starting at $i+1$ and $i$ differ by $f(i+k)-f(i)\in\{-h,0,h\}$.
Two nonzero multiples of $h$ of opposite signs differ by at least $2h$, so all the interval sums have the same sign.

Suppose first that every interval of length $k$ has sum at least $h$.
Let $n=bk+u$ with $0\le u<k$, and let $x=|\{i\in[n]:i>bk,\ f(i)=-r\}|$.
If an interval of length $k$ contains $y$ negative entries, then $sk-hy=h(sm-y)\ge h$, so $y\le sm-1$.
Since the last $u$ indices belong to the last interval of length $k$, we have $x\le sm-1$.
The $b$ consecutive blocks of length $k$ in $[bk]$ contribute at least $bh$ to $f([n])$.
The last $u$ entries have sum $s(u-x)-rx=su-hx$, whence $0=f([n])\ge bh+su-hx$.
It follows that $bh\le hx-su=rx-s(u-x)\le rx\le r(sm-1)$ and $su\le h(x-b)\le h(sm-1-b)$.
With $b=\lfloor n/k\rfloor$ and $u=n-bk$ these two inequalities become
\begin{equation}\label{eq:block}
 \left\lfloor\frac nk\right\rfloor\le\frac{r(sm-1)}{h}
 \quad\text{and}\quad
 n\le\left\lfloor\frac nk\right\rfloor\left(k-\frac hs\right)+\frac{h(sm-1)}s.
\end{equation}
In the bound for $n$ in \eqref{eq:block} we can replace $\lfloor n/k\rfloor$ by $r(sm-1)/h$, since $k-h/s=h(m-1/s)\ge0$.
Hence
\[
 n\le\frac{r(sm-1)}h\left(k-\frac hs\right)+\frac{h(sm-1)}s
   =(sm-1)(rm+1)=rs m^2+(s-r)m-1.
\]
If every interval of length $k$ has negative sum, then applying the same argument to $-f$ interchanges $r$ and $s$ and yields $n\le rs m^2+(r-s)m-1$.
In either case a sequence with no zero-sum interval of length $k$ has length at most $rs m^2+|s-r|m-1$ provided that $n\ge k$.
Thus $M(r,s,k)\le N(r,s,k)\le\max\{k,rs m^2+|s-r|m\}$, which proves the upper bound since $m=k/h$.

For the lower bound we construct a sequence of period $k+1$ with $rm-1$ positive entries in each period.
By symmetry we may assume that $r\le s$.
Let $\ell=rm+s+1$ and suppose that $m$ is large enough that $\ell\ge(s+2)rs+h+r$.
Then $\ell\le k+1$ since $k+1-\ell=s(m-1)$.
Let $I$ consist of the integers in $[\ell]$ other than the largest $s+2$ multiples of $rs$ in $[\ell]$.
The last $(s+2)rs$ integers in $[\ell]$ contain exactly $s+2$ multiples of $rs$.
Hence $|I|=\ell-(s+2)=rm-1$ and $[\ell-(s+2)rs]\subseteq I$.
Let $f$ be the periodic function on the positive integers with period $k+1$ such that $f(i)=s$ for $i\in I$ and $f(i)=-r$ for $i\in[k+1]\setminus I$.

We show that no $k$-term arithmetic progression has sum zero under $f$.
Assume to the contrary that $f(A)=0$ for some $A=\{a,a+d,\ldots,a+(k-1)d\}$ with $a,d$ positive integers.
Exactly $rm$ entries on $A$ are positive.
After adjoining $a+kd$, the number $y$ of positive entries on the resulting progression belongs to $\{rm,rm+1\}$.
Let $g=\gcd(d,k+1)$.
By Lemma~\ref{lem:residues}, each residue modulo $k+1$ congruent to $a$ modulo $g$ has multiplicity $g$ on the progression of length $k+1$.
It follows from the definition of $I$ that
\[
 y=g|\{i\in I:i\equiv a\pmod g\}|.
\]
Thus $g\mid y$ and $g\mid k+1$, whence $g\mid hy-r(k+1)$.
For $y=rm$ we have $hy-r(k+1)=-r$, and for $y=rm+1$ we have $hy-r(k+1)=s$.
Hence $g\mid r$ or $g\mid s$, so $g\le s$ and $g\mid rs$.

We now count the integers of $I$ congruent to $a$ modulo $g$.
All $s+2$ integers of $[\ell]\setminus I$ are divisible by $g$ since $g\mid rs$.
If $g\nmid a$, each of the $\lfloor\ell/g\rfloor$ complete blocks of $g$ consecutive integers in $[\ell]$ contains one integer congruent to $a$ modulo $g$.
All these integers belong to $I$.
Hence $y\ge g\lfloor\ell/g\rfloor\ge\ell-(g-1)\ge rm+2$, where the last inequality follows from $\ell=rm+s+1$ and $g\le s$.
If $g\mid a$, precisely $\lfloor\ell/g\rfloor-(s+2)$ of the multiples of $g$ in $[\ell]$ belong to $I$.
Thus $y=g(\lfloor\ell/g\rfloor-s-2)\le\ell-g(s+2)\le rm-1$.
Neither case allows $y\in\{rm,rm+1\}$.

We next determine a length $n$ for which $f([n])=0$.
The $rm-1$ positive entries in $[k+1]$ yield $f([k+1])=h(rm-1)-r(k+1)=-(h+r)$.
Thus $s$ complete periods have sum $-s(h+r)$, which is cancelled by $h+r$ entries equal to $s$.
Let $t=\lfloor(\ell-(s+2)rs)/(h+r)\rfloor$ and $n=ts(k+1)+t(h+r)$.
By the choice of $t$, we have $t\ge1$ and $t(h+r)\le\ell-(s+2)rs<k+1$.
For $1\le i\le t(h+r)$ we have $i\in[\ell-(s+2)rs]\subseteq I$ and hence $f(ts(k+1)+i)=f(i)=s$.
Thus $f([n])=-ts(h+r)+st(h+r)=0$.
No $k$-term arithmetic progression in $[n]$ has sum zero under $f$, so $M(r,s,k)\ge n+1$.
Since $\ell-(s+2)rs=rm+O_{r,s}(1)$, we have $t=rm/(h+r)+O_{r,s}(1)$.
Substituting $m=k/h$ and $h=r+s$, we obtain
\[
 n=tsk+2ht=\frac{rs}{h(h+r)}k^2+O_{r,s}(k).
\]
For $r>s$, the bound with $h+s$ in place of $h+r$ follows from $M(r,s,k)=M(s,r,k)$.
\end{proof}

For sequences of period $k+1$, the leading constant $rs/(h(h+\min\{r,s\}))$ in the lower bound of Theorem~\ref{thm:bounds} is best possible.

\begin{proposition}\label{prop:period}
Let $f\colon[n]\to\{-r,s\}$ satisfy $f([n])=0$ and $f(i+k+1)=f(i)$ whenever $1\le i\le n-k-1$.
If $f(A)\ne0$ for every $k$-term arithmetic progression $A\subseteq[n]$, then
\[
 n\le \frac{rs}{h(h+\min\{r,s\})}k^2+O_{r,s}(k).
\]
\end{proposition}
\begin{proof}
We first show that the number of positive entries in one period is neither $rm$ nor $rm+1$.
We may assume that $n\ge2(k+1)$, since otherwise $n=O(k)$.
Let $x=|\{i\in[k+1]:f(i)=s\}|$, so that $f([k+1])=hx-r(k+1)$.
By periodicity, $f(\{i+1,\ldots,i+k\})=f([k+1])-f(i)$ for every $i\in[k+1]$.
If $x=rm$, then $f([k+1])=-r$ and the first period contains $k+1-x=sm+1$ entries equal to $-r$.
If $x=rm+1$, then $f([k+1])=s$ and the first period contains $rm+1$ entries equal to $s$.
In either case there exists $i\in[k+1]$ with $f(i)=f([k+1])$, whence $f(\{i+1,\ldots,i+k\})=0$, a contradiction.
If $x\ge rm+2$, then $-f$ satisfies the hypotheses with $r$ and $s$ interchanged and has $k+1-x\le sm-1$ positive entries per period.
We may therefore assume that $x\le rm-1$.

We next bound the number $\lfloor n/(k+1)\rfloor$ of complete periods.
Each period has sum $hx-r(k+1)\le h(rm-1)-r(k+1)=-(h+r)$.
The remaining entries form a possibly empty initial segment of one period and hence contain at most $x$ positive entries.
It follows that $0=f([n])\le -(h+r)\lfloor n/(k+1)\rfloor+sx$.
Since $x\le rm-1$ and $n/(k+1)<\lfloor n/(k+1)\rfloor+1$, we obtain
\[
 n<(k+1)\left(1+\frac{s(rm-1)}{h+r}\right)
   =\frac{rs}{h(h+r)}k^2+O_{r,s}(k).
\]
Interchanging $r$ and $s$ replaces $h(h+r)$ by $h(h+s)$, and $\min\{h(h+r),h(h+s)\}=h(h+\min\{r,s\})$.
\end{proof}

\section{Exact values and the upper bound}\label{sec:exact}

For the lower bound in Theorem~\ref{thm:exact}, we start with the first $rs m^2-rm$ entries of a sequence of period $k$.
We change $-r$ to $s$ at the indices congruent to $sm$ modulo the prime $k-c$.

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
Suppose that $h\mid m$ and that either $h$ is odd or $4\mid m$.
Let $c$ be an integer with $1\le c\le h/r$ such that $p=k-c$ is prime.
Let $b=rs m/h-1$, an integer since $h\mid m$.
If $rs\ge2$, then $b\ge rs-1\ge1$.
If $r=s=1$, then $4\mid m$ and $b=m/2-1\ge1$.
Since $h(b+1)=rsm$ and $k=hm$, we have $bk+sm=(b+1)k-rm=rs m^2-rm\ge k$.

We first show that $N(r,s,k)\le bk+sm+1$.
Let $n\ge k$ and let $f\colon[n]\to\{-r,s\}$ satisfy $f([n])=0$.
Suppose that no interval of length $k$ has sum zero.
The interval sums are nonzero multiples of $h$ and two successive sums differ by at most $h$, so all have the same sign.
For positive sums, the first inequality in \eqref{eq:block} implies
\[
 \left\lfloor\frac nk\right\rfloor
 \le\left\lfloor\frac{r(sm-1)}h\right\rfloor
 =\left\lfloor b+1-\frac rh\right\rfloor=b,
\]
where $b$ is an integer and $0<r/h<1$.
Since $k-h/s\ge0$, we can replace $\lfloor n/k\rfloor$ by $b$ in the upper bound for $n$ in \eqref{eq:block}.
With $h(b+1)/s=rm$ we obtain
\[
 n\le b\left(k-\frac hs\right)+\frac{h(sm-1)}s
   =bk+hm-\frac{h(b+1)}s=bk+sm.
\]
For negative sums we apply \eqref{eq:block} to $-f$.
Interchanging $r$ and $s$ preserves $b$ and yields $\lfloor n/k\rfloor\le\lfloor s(rm-1)/h\rfloor=\lfloor b+1-s/h\rfloor=b$.
In this case $h(b+1)/r=sm$, whence $n\le bk+hm-h(b+1)/r=bk+rm\le bk+sm$ by $r\le s$.
Thus $N(r,s,k)\le bk+sm+1$.

We prove $M(r,s,k)\ge bk+sm+1$ by constructing a zero-sum sequence of length $n=bk+sm$.
Let $f_0$ have period $k$ on the positive integers, with $f_0(i)=-r$ for $1\le i\le sm$ and $f_0(i)=s$ for $sm<i\le k$.
One period has sum $-r(sm)+s(rm)=0$.
The $b$ complete periods are followed by $sm$ entries equal to $-r$, whence $f_0([n])=-rsm=-h(b+1)$.
Since replacing $-r$ by $s$ increases the sum by $h$, we need exactly $b+1$ such changes.
For $i\in[n]$, let
\[
 f(i)=
 \begin{cases}
 s & \text{if }i\equiv sm\pmod p,\\
 f_0(i)& \text{otherwise}.
 \end{cases}
\]

We determine the indices at which $f$ differs from $f_0$ and verify that $f([n])=0$.
Since $h\mid m$ and $m>0$, we have $c\le h/r\le m\le rm$, so $sm-p=c-rm\le0$.
Moreover, $(b+1)c=rs mc/h\le sm$, whence $sm+(b+1)p=(b+1)k+sm-(b+1)c\ge(b+1)k>n$.
Since $sm+bp\le sm+bk=n$, the indices congruent to $sm$ modulo $p$ in $[n]$ are precisely
\[
 sm+jp=jk+sm-jc,\qquad 0\le j\le b.
\]
The inequality $(b+1)c\le sm$ implies $1\le c\le sm-bc\le sm-jc\le sm$.
Thus $sm+jp$ belongs to $\{jk+1,\ldots,jk+sm\}$ even for $j=b$.
It follows that $f_0(sm+jp)=f_0(sm-jc)=-r$ for every $0\le j\le b$, and hence $f([n])=f_0([n])+h(b+1)=0$.

We next count the indices congruent to $sm$ modulo $p$ in a $k$-term arithmetic progression $A=\{a,a+d,\ldots,a+(k-1)d\}\subseteq[n]$, where $a,d$ are positive integers.
Since $4rs\le h^2$, we have $(k-1)d\le n-1<rs m^2\le k^2/4$.
Together with $c\le m=k/h\le k/2$, this yields $d<k^2/(4(k-1))\le k/2\le k-c=p$.
Since $p$ is prime, $\gcd(d,p)=1$.
By Lemma~\ref{lem:residues} with $\ell=p$, the first $p$ indices of $A$ represent every residue modulo $p$ once.
For $0\le j<c$ we have $a+(p+j)d\equiv a+jd\pmod p$.
Since $k=p+c$ and $c\le k/2\le p$, the last $c$ indices of $A$ repeat $c$ distinct residues among the first $p$.
In particular, the residue of $sm$ appears once among the first $p$ indices and at most once among the last $c$, whence $e=|\{i\in A:i\equiv sm\pmod p\}|\in\{1,2\}$.

We prove $f(A)\ne0$ by counting the negative entries of $f_0$ on $A$.
Assume to the contrary that $f(A)=0$, so that $|\{i\in A:f(i)=-r\}|=sm$.
At each of the $e$ indices congruent to $sm$ modulo $p$ we have $f(i)=s$ and $f_0(i)=-r$.
For every other $i\in A$, we have $f_0(i)=f(i)$, so $f_0$ has exactly $sm+e$ negative entries on $A$.
Let $g=\gcd(d,k)$.
By Lemma~\ref{lem:residues} with $\ell=k$ and the definition of $f_0$,
\begin{equation}\label{eq:negative}
 sm+e=|\{i\in A:f_0(i)=-r\}|
     =g|\{i\in[sm]:i\equiv a\pmod g\}|.
\end{equation}
Since $g\mid sm+e$ and $g\mid k$, we obtain $g\mid h(sm+e)-sk=he$.

We claim that $g\mid m$.
If $e=1$, then $g\mid h$ and $h\mid m$.
Suppose that $e=2$.
If $h$ is odd, then $g\mid\gcd(hm,2h)=h\gcd(m,2)$.
Since $h$ and $\gcd(m,2)$ are coprime divisors of $m$, we have $g\mid m$.
If $h$ is even, then $4\mid m$ by hypothesis.
Since $g\mid sm+2$ and $sm+2\equiv2\pmod4$, we have $4\nmid g$.
If $g$ is odd, then $g\mid 2h$ implies $g\mid h$.
If $g$ is even, then $g/2$ is odd and $g/2\mid h=2(h/2)$.
Since $\gcd(g/2,2)=1$, we have $g/2\mid h/2$.
In both cases $g\mid h$ and hence $g\mid m$.

We now count the negative entries of $f_0$ on $A$ using $g\mid m$.
Since $g\mid sm$, the interval $[sm]$ splits into $sm/g$ blocks of $g$ consecutive integers, each containing exactly one index congruent to $a$ modulo $g$.
By \eqref{eq:negative}, $sm+e=g(sm/g)=sm$, contrary to $e\in\{1,2\}$.
Hence $f(A)\ne0$ for every $k$-term arithmetic progression $A\subseteq[n]$.
Since $f([n])=0$, the definition of $M(r,s,k)$ now implies $M(r,s,k)>n$.
Together with the upper bound for $N(r,s,k)$ this yields
\[
 rs m^2-rm+1=n+1\le M(r,s,k)\le N(r,s,k)\le n+1.
\]

Finally, the choice $c=1$ works for infinitely many $m$.
Since $\gcd(-1,2h^2)=1$, Lemma~\ref{lem:nt}(2) yields infinitely many primes $p\equiv-1\pmod{2h^2}$.
For each such prime let $m=(p+1)/h$.
Then $2h\mid m$, so $h\mid m$ and, if $h$ is even, $4\mid m$.
Moreover, $1\le h/r$ and $k-1=hm-1=p$, so distinct primes yield distinct admissible values of $m$.
\end{proof}

\begin{corollary}\label{cor:limsup}
For all positive integers $r,s$, we have
\[
 \limsup_{\substack{k\to\infty\\ h\mid k}}\frac{M(r,s,k)}{k^2}=\frac{rs}{h^2}.
\]
\end{corollary}
\begin{proof}
Theorem~\ref{thm:bounds} yields $M(r,s,k)/k^2\le rs/h^2+O_{r,s}(1/k)$ for $h\mid k$.
By Theorem~\ref{thm:exact} and symmetry, $M(r,s,k)/k^2=rs/h^2-\min\{r,s\}/(hk)+1/k^2$ for infinitely many multiples $k$ of $h$.
Along these multiples $M(r,s,k)/k^2$ tends to $rs/h^2$, so the limit superior is at least $rs/h^2$.
\end{proof}

\section{Good shifts}\label{sec:shifts}

For a nonnegative integer $\alpha$, the possible sums of $\alpha$ entries in $\{-r,s\}$ form the set
\[
 S_\alpha(r,s)=\{-r\alpha+hj:j\in\mathbb Z,\ 0\le j\le\alpha\},
\]
where $j$ is the number of entries equal to $s$.
Following Sun \cite[Definitions 4.1 and 4.2]{Sun}, we call $\alpha$ a good shift for $(r,s,k)$ if $\gcd(k+\alpha,w)=1$ for every $w\in S_\alpha(r,s)$.
For $\alpha=1$ this condition reduces to $\gcd(k+1,rs)=1$.
For coprime $r<s$ and a good shift $\alpha$ for $(r,s,k)$, Sun \cite[Theorem~4.6]{Sun} constructed a sequence of period $k+\alpha$ and proved that
\[
 M(r,s,k)\ge \bigl(r(k+\alpha)+h+s\alpha\bigr)\left\lfloor\frac{sm-1}{r(h+s\alpha)}\right\rfloor.
\]
If $\alpha\ge1$ and $\alpha=o(k)$, then $(sm-1)/(r(h+s\alpha))\asymp_{r,s}k/\alpha\to\infty$, so $M(r,s,k)=\Omega_{r,s}(k^2/\alpha)$.

For coprime $r<s$, a prime $k+\alpha$ with $\alpha\ge1$ and $\alpha=o(k)$ ensures that $\alpha$ is a good shift for all sufficiently large $k$ \cite[proof of Theorem~1.15]{Sun}.
Since $h\mid k$ and $k+\alpha>k\ge h>1$, we have $h\nmid\alpha$.
Thus $0\notin S_\alpha(r,s)$, for otherwise $h\mid r\alpha$ and $\gcd(r,h)=1$ would imply $h\mid\alpha$.
Since $s\alpha<k+\alpha$ for all sufficiently large $k$, every $w\in S_\alpha(r,s)$ satisfies $0<|w|\le s\alpha<k+\alpha$.
Thus $\gcd(k+\alpha,w)=1$ for every such $w$, so $\alpha$ is a good shift.

Baker, Harman and Pintz \cite[Theorem~1]{BHP} proved that $[x-x^\theta,x]$ contains a prime for $\theta=0.525$ and all sufficiently large $x$.
Li \cite[Theorem~3]{Li} proved the same assertion for $\theta=0.52-\varepsilon$ with some absolute $\varepsilon>0$.
For $x=k+2k^\theta$ and all sufficiently large $k$, we have $x<2k$ and hence $x^\theta<(2k)^\theta<2k^\theta$.
Thus $x-x^\theta>k$, so there is a prime $k+\alpha$ with $1\le\alpha\le2k^\theta$.
Since $2k^\theta=o(k)$, this $\alpha$ is a good shift for coprime $r<s$ and all sufficiently large $k$.
Hence $k^2/\alpha\ge k^{2-\theta}/2$ yields Sun's exponent $1.475$ for $\theta=0.525$ and $M(r,s,k)=\Omega_{r,s}(k^{1.48+\varepsilon})$ for $\theta=0.52-\varepsilon$.
Symmetry and division by $\gcd(r,s)$ reduce the general case to coprime $r\le s$, and Sun \cite[Theorem~1.14]{Sun} proved a quadratic lower bound for $r=s=1$.

\begin{theorem}\label{thm:shifts}
Let $r,s$ be coprime positive integers with $r\le s$.
The following statements are equivalent.
\begin{enumerate}
\item There exists a positive integer $B$ such that for every positive multiple $k$ of $h=r+s$ there exists a good shift $\alpha\le B$ for $(r,s,k)$.
\item $(r,s)\in\{(1,1),(1,2)\}$.
\end{enumerate}
Moreover, if $s\ge3$, then there exists a constant $c_{r,s}>0$ such that for infinitely many positive multiples $k$ of $h$ no integer $\alpha$ with $0\le\alpha\le c_{r,s}\log k$ is a good shift for $(r,s,k)$.
\end{theorem}
\begin{proof}
For $(r,s)\in\{(1,1),(1,2)\}$, assertion (1) holds with $B=2$ by Sun \cite[Examples 4.3 and 4.4]{Sun}.
Indeed, $S_1(1,1)=\{-1,1\}$, so $1$ is a good shift for every even $k$.
For $(r,s)=(1,2)$, we have $S_1(1,2)=\{-1,2\}$ and $S_2(1,2)=\{-2,1,4\}$.
If $k$ is even, then $k+1$ is odd and $1$ is a good shift.
If $k$ is odd, then $k+2$ is odd and $2$ is a good shift.

It remains to consider $s\ge3$, since $r\le s$ and $\gcd(r,s)=1$.
For each positive integer $B$ we construct a positive multiple $k$ of $h$ for which no integer $\alpha$ with $0\le\alpha\le B$ is a good shift.
We require $k\equiv h\pmod{2h}$, so that $h\mid k$ and $k\equiv h\pmod 2$.
For $0\le\alpha\le B$, both $-r\alpha$ and $s\alpha$ belong to $S_\alpha(r,s)$.
If $\gcd(\alpha,h)>1$, then a common prime divisor of $\alpha$ and $h$ divides both $k+\alpha$ and $-r\alpha$.
In particular, $\alpha=0$ is not a good shift.
Suppose that $\alpha\equiv h\pmod2$, so that $k+\alpha$ is even.
If $\alpha$ is even, both $-r\alpha$ and $s\alpha$ are even.
If $\alpha$ is odd, then $h=r+s$ is odd, so one of $r,s$ is even.
In either case $2$ divides both $k+\alpha$ and an element of $S_\alpha(r,s)$.
Thus we need only consider integers $\alpha$ satisfying
\begin{equation}\label{eq:candidates}
 1\le\alpha\le B,\qquad \gcd(\alpha,h)=1,\qquad \alpha\not\equiv h\pmod2.
\end{equation}

We impose congruences on $k$ that exclude all shifts satisfying \eqref{eq:candidates} with at most one exception.
Let $u=r$ if $s=r+1$ and $s$ is even, and let $u=s$ otherwise.
If $u=r$, then $s\ge4$ and $r=s-1\ge3$.
Thus $u\ge3$ in both cases, and $\gcd(u,h)=1$ since $\gcd(r,s)=1$.
For $\alpha$ satisfying \eqref{eq:candidates}, the values $j=\alpha-1$ and $j=1$ in the definition of $S_\alpha(r,s)$ yield $s\alpha-h\in S_\alpha(r,s)$ and $h-r\alpha\in S_\alpha(r,s)$.
Thus $u\alpha-h\in S_\alpha(r,s)$ if $u=s$, and $h-u\alpha\in S_\alpha(r,s)$ if $u=r$.
If $h$ is even, then $u$ and $\alpha$ are odd, and if $h$ is odd, then $\alpha$ is even.
In both cases $u\alpha-h$ is odd and hence nonzero.
Moreover, $\gcd(u\alpha-h,u)=\gcd(h,u)=1$ and $\gcd(u\alpha-h,h)=\gcd(u\alpha,h)=1$.

The identity $u(k+\alpha)=(uk+h)+(u\alpha-h)$ allows us to use one congruence for all $\alpha$ for which a prime $p$ divides $u\alpha-h$.
For every odd prime $p\le uB+h$ with $p\nmid uh$, we require
\begin{equation}\label{eq:primes}
 uk\equiv-h\pmod p.
\end{equation}
Suppose that $\alpha$ satisfies \eqref{eq:candidates} and $|u\alpha-h|>1$.
Let $p$ be a prime divisor of $u\alpha-h$.
Then $p$ is odd, $p\nmid uh$ and $p\le|u\alpha-h|\le uB+h$.
By \eqref{eq:primes}, $u(k+\alpha)\equiv-h+u\alpha\equiv0\pmod p$, whence $p\mid k+\alpha$ since $p\nmid u$.
The prime $p$ also divides an element of $S_\alpha(r,s)$, so $\alpha$ is not a good shift.

It remains to exclude a shift $\alpha$ satisfying both \eqref{eq:candidates} and $|u\alpha-h|=1$.
There is at most one such $\alpha$, since $u\alpha\in\{h-1,h+1\}$ and the two possible values differ by $2<u$.

We show that $u$ is odd if this exceptional $\alpha$ exists.
If $u=s$, then $3s-h=2s-r>1$, whence $\alpha\in\{1,2\}$.
For $\alpha=1$ we have $r=|s-h|=1$, and \eqref{eq:candidates} implies that $h$ is even.
Hence $s=h-1$ is odd.
For $\alpha=2$ we have $s-r=|2s-h|=1$, so $s$ must be odd, since otherwise the definition of $u$ would imply $u=r$.
If $u=r$, then $s=r+1$ is even and $u=s-1$ is odd.
In this case $h=2u+1$ and $u(\alpha-2)\in\{0,2\}$, so $\alpha=2$ since $u\ge3$.

If the exceptional shift $\alpha$ exists, let $q$ be a prime divisor of $u$ and require $k\equiv-\alpha\pmod q$.
Then $q\mid k+\alpha$, and $q$ divides $-r\alpha$ if $u=r$ and $s\alpha$ if $u=s$.
Since both $-r\alpha$ and $s\alpha$ belong to $S_\alpha(r,s)$, the exceptional shift is not good.

We now solve $k\equiv h\pmod{2h}$ together with \eqref{eq:primes} and, in the exceptional case, $k\equiv-\alpha\pmod q$.
Each prime $p$ in \eqref{eq:primes} satisfies $p\nmid 2uh$, so $p\nmid 2h$ and $uk\equiv-h\pmod p$ determines $k$ uniquely modulo $p$.
If $q$ is needed, then $u$ is odd and $\gcd(u,h)=1$.
Thus $q\mid u$ implies $q\nmid 2h$ and $q\ne p$ for every prime $p$ in \eqref{eq:primes}.
Let $\ell$ be the product of $2h$, the primes in \eqref{eq:primes} and, if needed, $q$.
The moduli are pairwise coprime, so Lemma~\ref{lem:nt}(1) with $n=\ell$ yields a unique solution modulo $\ell$.
Let $k$ be the representative with $\ell\le k<2\ell$.
Then $h\mid k$ and no integer $0\le\alpha\le B$ is a good shift for $(r,s,k)$.
Since $B$ is arbitrary, assertion (1) fails for $s\ge3$.

Finally, we compare $\log k$ with $B$.
Every prime $p\le uB+h$ with $p\nmid 2uh$ divides $\ell$.
Only finitely many primes divide $2uh$, so $\ell\to\infty$ as $B\to\infty$.
The inequality $k\ge\ell$ therefore ensures infinitely many distinct values of $k$.
Since $q\le u$ whenever $q$ is needed, we have $k<2\ell\le4hu\prod_{p\le uB+h}p$, where $p$ runs over the primes.
By Lemma~\ref{lem:nt}(3) with $n=uB+h$,
\[
 \log k\le\log(4hu)+\pi(uB+h)\log(uB+h)\le\log(4hu)+6(uB+h).
\]
Since $B\ge1$, we have $\log k\le (6u+6h+\log(4hu))B$.
Thus $B\ge c_{r,s}\log k$ with $c_{r,s}=1/(6u+6h+\log(4hu))$.
Hence no integer $0\le\alpha\le c_{r,s}\log k$ is a good shift for any of these $k$.
\end{proof}

\section*{Acknowledgements}
This work was supported by the National Natural Science Foundation of China (Grant No. 12671389).

\section*{Declaration of generative AI and AI-assisted technologies}
The authors used a large language model during the preparation of this manuscript for assistance with mathematical exploration, checking arguments, organization and language editing.
The authors are responsible for the mathematical statements, proofs, references and final text.

\end{document}